\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Asymptotic Completeness for Particles and Kinks in the Two-Vacuum Quartic Field Theory},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Hil}{\mathcal{H}}
\newcommand{\Ksp}{\mathcal{K}}
\newcommand{\Falg}{\mathcal{F}}
\newcommand{\Aalg}{\mathcal{A}}
\newcommand{\Res}{\mathcal{R}}
\newcommand{\Vac}{\Omega}
\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ran}{\mathrm{Ran}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}

\begin{document}

\title{Asymptotic Completeness for Particles and Kinks in the Two-Vacuum Quartic Field Theory}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We prove asymptotic completeness at all energies for the continuum $(1+1)$-dimensional real scalar $\phi^4_2$ theory at zero external field in its gapped two-vacuum phase. For every quartic coupling $\lambda>0$ and mass parameter $\mu$ in this regime, the incoming and outgoing scattering spaces separately exhaust the physical Hilbert space of the $+$ vacuum. The channels include all positive point masses, with neutral bound states, kinks and antikinks ordered so that adjacent vacua match and both ends are $+$. In one spatial dimension two walls can enclose an arbitrarily long interval of the opposite vacuum without a bulk energy penalty. We count the endpoints by passing to a local $\mathbb Z_2$-graded sign-disorder extension with a single vacuum and gap at least $m/2$, where $m$ is the pure-phase gap. We construct the wave operators there, exclude a slow continuous-mass remainder by fixed-radius reconstruction, and project to even grading after forming scattering products. Exhaustion implies that the wall sector has at least one mass eigenvalue, necessarily at least $m/2$.
\end{abstract}

\maketitle

\section{Introduction and Physical Mechanism}
\label{sec:intro}

Can scattering states of stable particles and topological excitations account for the entire Hilbert space of a broken-symmetry vacuum? In one spatial dimension, finite-energy configurations can contain pairs of domain walls enclosing arbitrarily long intervals of the opposite vacuum. A single wall changes the vacuum at infinity and belongs to a different sector. Dybalski and G\'erard~\cite{DG} (Sec.~1, near footnote~2) asked about extending their completeness criterion to theories enlarged by soliton sectors, explicitly mentioning two-phase $P(\phi)_2$. Their detector construction under mass-shell assumptions (Theorems~2.8--2.9) motivates the distinction between identifying a scattering subspace and exhausting the vacuum space.

Schlingemann~\cite{S0,S1} constructed positive-energy interpolating states and analyzed a half-gap lower bound. A lower bound on the spectrum leaves open the presence of a mass eigenvalue. Bajnok and L\'ajer~\cite{BL} illustrate the neutral and kink channels in periodic and antiperiodic truncated spectra (Figs.~6--12, 18--21 and 24).

In a series of preprints, Goel~\cite{G1,G2,G3,GO} studied asymptotic completeness at all energies in purely particle regimes: the symmetric phase and nonzero-magnetic-field phase of two-dimensional Ising and $\phi^4_2$ field theories~\cite{G2} (superseding~\cite{G1}), the high-temperature three-dimensional Ising field theory~\cite{G3}, and the ordered three-dimensional Ising magnet~\cite{GO}. The zero-field broken phase of $\phi^4_2$ was explicitly identified as outside the scope of~\cite{G2} (p.~5, ``What is not covered'').

Two distinct physical obstructions separate the zero-field two-vacuum $(1+1)$-dimensional problem from both the nonzero-field case and higher-dimensional ordered phases:
\begin{enumerate}
\item \emph{Zero-dimensional domain boundaries.} In a nonzero external field $h\neq 0$, a wrong-phase region incurs a bulk energy penalty proportional to its length; the homogeneous-field proof in~\cite{G2} (Lemma~9.7) explicitly divides by $h$ and fails at $h=0$. In three-dimensional ordered magnets~\cite{GO} (Theorem~4.1, Corollary~4.2, Secs.~4.2 and~5), multi-box wrong-phase suppression relies on the growth of boundary area with droplet size in $d\ge 2$ spatial dimensions. On a one-dimensional line at $h=0$, by contrast, two interfaces surround arbitrarily many spatial tiles of the opposite vacuum at fixed finite energy. In counting excitations, a tile occupied only by the opposite vacuum should count as \emph{empty} when bounding the number of excitations at fixed total energy.
\item \emph{Free-bridge correlations versus long-range forces.} Conditioning purely on the endpoints of a massive wall across Euclidean time $T$ retains a correlation of order $1/T$ even for a freely moving massive wall (Supplemental Material (SM)~\cite{SM}, Part~I, Sec.~1). This slow decay is purely kinematic and does not indicate a long-range interaction, yet it obstructs naive Euclidean boundary-conditioning estimates in the original field algebra.
\end{enumerate}

The physical resolution of both obstructions is to \emph{change the local algebra before counting occupied regions}. Using the local sign-soliton automorphism of M\"uger~\cite{M} (Sec.~2, Eq.~(2.8), Sec.~4, Eq.~(4.1), Lemmas~4.1--4.3, Theorems~3.14 and~4.4), we embed the even observable net into a local $\mathbb{Z}_2$-graded sign-disorder net $D$ acting on $\Ksp = \Hil_+ \oplus \Hil_+$ with grading $Z = \mathrm{diag}(1,-1)$. The extension retains a local operator $W_I$ for each sign-change endpoint while possessing a \emph{single} vacuum $\Vac=(\Vac_{\mathrm{vac},+},0)$ and a positive mass gap bounded below by $b_0 = m/2$. Inside this extended local theory, tiles in the interior of a long $-$ domain are genuinely vacuum-like, so occupation counting applies uniformly to neutral particles and wall endpoints alike. We prove complete asymptotic exhaustion on $\Ksp$, constructing unitary wave maps $\Omega_\pm : \Gamma_s(\mathfrak{p}) \to \Ksp$ on the symmetric Fock space over all positive point-mass states $\mathfrak{p} = \mathfrak{p}_0 \oplus \mathfrak{p}_1$, and project onto the even grading block \emph{after} forming the Fock space. Even total parity enforces that the asymptotic vacuum starts in $+$, flips across each odd kink or antikink packet, remains invariant across even neutral packets, and returns to $+$ at spatial $+\infty$.

Part~I of the SM derives pure-phase clustering, the local sign-disorder extension, the two-filter operator bound, raw slices, modular boost control and compactness. Part~II constructs the multiscale splitting, separated wave operators, slow-space reconstruction and ordered physical channels. Throughout, Part~I and Part~II refer to the two parts of the SM.

\section{Model, Scattering Channels, and Main Theorem}
\label{sec:model}

\subsection{The continuum quartic theory in the two-vacuum regime}

We consider the $(1+1)$-dimensional continuum real scalar field theory defined formally by the Euclidean action density at zero external field,
\begin{equation}
\mathcal{L}_E(\phi) = \tfrac12 |\nabla\phi|^2 + \tfrac12 \phi^2 + \lambda :\!\phi^4\!:_1 + \tfrac{\mu}{2} :\!\phi^2\!:_1,
\label{eq:action}
\end{equation}
where $:\!\cdot\!:_1$ denotes Wick ordering with respect to the massive free Euclidean covariance $(-\Delta + 1)^{-1}$ of mass $1$. Constructively, we adopt the Dirichlet finite-square lattice regularization of~\cite{G2} (Sec.~2.5, Eq.~(2.1), Eq.~(2.8), Lemmas~2.9--2.10) with lattice spacing $a>0$ and an auxiliary homogeneous field $0 < h \le 1$, taking limits in the strict order
\begin{equation}
a \downarrow 0 \;\longrightarrow\; \text{volume } \Lambda \uparrow \mathbb{R}^2 \;\longrightarrow\; h \downarrow 0.
\label{eq:eucl-limits}
\end{equation}
In the standard scalar ferromagnet construction, positive external source selects the unique extremal pure state at $h>0$, and the $h\downarrow 0$ limit yields the maximal zero-field pure vacuum $\omega_+$ (equivalently selected by ordered positive boundary conditions), while negative field $h\uparrow 0$ or field reflection $\theta:\phi\mapsto -\phi$ yields the reflected pure vacuum $\omega_- = \omega_+ \circ \theta$ (Supplemental Material, Part~I, Sec.~2.1).

\emph{Parameter hypothesis.}---Fix any $\lambda > 0$ and any $\mu \in \mathbb{R}$ for which the zero-field infinite-volume continuum theory~\eqref{eq:action} possesses exactly two translation-invariant pure vacua $\omega_+$ and $\omega_-$, and each pure phase has a positive mass gap $m > 0$ above its vacuum. Only the final zero-field pure states are assumed to have this mass gap.

Let $(\Hil_+, \Vac_{\mathrm{vac},+}, H_+, P_+)$ be the physical GNS Hilbert space of $\omega_+$ on the infinite spatial line, with Hamiltonian $H_+ \ge 0$, momentum $P_+$, invariant mass operator $M_+ = (H_+^2 - P_+^2)^{1/2}$, and local observable net $F$. By $\theta$-symmetry, the $-$ pure phase carries unitarily equivalent translation generators and the same gap $m$.

\subsection{Single-particle species and ordered channels}

Stable single-particle states are drawn from the positive point spectrum of the mass operator $M = (H^2 - P^2)^{1/2}$ in the following positive-energy sectors connecting left and right pure vacua $\sigma_L, \sigma_R \in \{+,-\}$:
\begin{itemize}
\item \emph{Neutral particles} ($\sigma_L = \sigma_R$): all positive mass eigenvalues in the $(+,+)$ sector (and by $\theta$-reflection in the $(-,-)$ sector), including internal degeneracies and any neutral bound states.
\item \emph{Kinks and antikinks} ($\sigma_L \neq \sigma_R$): all positive mass eigenvalues in the $(+,-)$ wall sector (realized by the positive-energy right sign soliton $\rho$ of Sec.~\ref{sec:local}) and its $\theta$-reflected $(-,+)$ sector.
\end{itemize}

To define the physical incoming and outgoing scattering spaces $\Hil_+^{\mathrm{in}}$ and $\Hil_+^{\mathrm{out}}$ inside $\Hil_+$, consider any finite sequence of $n \ge 1$ single-particle wave packets $(\psi_1, \dots, \psi_n)$ ordered by asymptotic spatial position from left to right, with consecutive asymptotic vacuum labels matching ($\sigma_{R,d} = \sigma_{L,d+1}$ for $1 \le d < n$) and boundary vacua fixed to $+$ on both ends ($\sigma_{L,1} = \sigma_{R,n} = +$). Arbitrarily many intermediate switches between $+$ and $-$ are permitted. First restrict to packets whose compact velocity supports are pairwise disjoint and ordered strictly increasingly for $t \to +\infty$ (decreasingly for $t \to -\infty$), take the $t \to -\infty$ and $t \to +\infty$ scattering limits of their spatially localized products in the extended theory, restricted to the even block, and then take the closed linear span together with the vacuum $\mathbb{C}\Vac_{\mathrm{vac},+}$ to define $\Hil_+^{\mathrm{in}}$ and $\Hil_+^{\mathrm{out}}$. Arbitrary particle production, annihilation, and neutral-to-kink-pair rearrangements are allowed, with no upper bound on total energy.

\subsection{Main theorem and scope}

\begin{theorem}[Asymptotic completeness with kinks]
\label{thm:main}
Let $\lambda > 0$ and $\mu \in \mathbb{R}$ be any parameters for which the continuum zero-field $\phi^4_2$ theory~\eqref{eq:action} has exactly two translation-invariant pure vacua $\omega_+, \omega_-$ with pure-phase mass gap $m > 0$. Then:
\begin{enumerate}
\item[\textnormal{(i)}] \emph{Completeness at all energies:} The incoming and outgoing scattering spaces exhaust the physical $+$ vacuum Hilbert space,
\begin{equation}
\Hil_+^{\mathrm{in}} = \Hil_+^{\mathrm{out}} = \Hil_+.
\label{eq:main-ac}
\end{equation}
\item[\textnormal{(ii)}] \emph{Graded wave operators and spectral resolution:} In the local $\mathbb{Z}_2$-graded sign-disorder extension $(\Ksp, D, \Vac, Z)$ of Sec.~\ref{sec:local} with positive point-mass one-particle space $\mathfrak{p} = \mathfrak{p}_0 \oplus \mathfrak{p}_1$, there exist unitary wave operators $\Omega_\pm : \Gamma_s(\mathfrak{p}) \to \Ksp$ intertwining space-time translations and the grading $Z \Omega_\pm = \Omega_\pm \Gamma_s(1 \oplus (-1))$. Their even restrictions $U_\pm : \Gamma_s(\mathfrak{p})_{\mathrm{even}} \to \Hil_+$ are unitary onto $\Hil_+^{\mathrm{out}}$ ($+$) and $\Hil_+^{\mathrm{in}}$ ($-$). For every vector $\psi \in \Hil_+$ and every joint energy-momentum Borel set $\Delta \subset \mathbb{R}^2$, setting $Q_\pm = U_\pm U_\pm^*$ and letting $P_+(\Delta)$ denote the joint spectral projection of $(H_+, P_+)$, put $E_\alpha=\sum_d\omega_{m_d}(p_d)$ and $p_\alpha=\sum_d p_d$ for list $\alpha$. Then
\begin{equation}
\begin{aligned}
\|P_+(\Delta)\psi\|^2 ={}&
1_\Delta(0,0)|\langle \Vac_{\mathrm{vac},+}, \psi\rangle|^2 \\
&+ \sum_{\alpha \neq \varnothing,\,\mathrm{even}}
   \int_{\mathrm{ordered}_\pm}
   1_\Delta(E_\alpha,p_\alpha) \\
&\qquad\qquad \times |(U_\pm^* \psi)_\alpha|^2\,\dd\nu_\alpha \\
&+ \|(1 - Q_\pm) P_+(\Delta)\psi\|^2,
\end{aligned}
\label{eq:spectral-id}
\end{equation}
where $\omega_{m_d}(p_d) = (m_d^2 + p_d^2)^{1/2}$, $\nu_\alpha$ is the ordered tensor measure accounting for all mass multiplicities, and the residual term $\|(1 - Q_\pm) P_+(\Delta)\psi\|^2$ vanishes identically because $Q_\pm = 1_{\Hil_+}$.
\item[\textnormal{(iii)}] \emph{Existence of a kink mass eigenvalue:} The odd one-particle mass eigenspace is nonzero, $\mathfrak{p}_1 \neq \{0\}$, and every wall mass eigenvalue satisfies $m_{\mathrm{kink}} \ge m/2$.
\end{enumerate}
\end{theorem}

\begin{remark}[Scope and representation structure]
\label{rem:scope}
Equation~\eqref{eq:spectral-id} retains the residual for an intertwining isometry until exhaustion establishes $Q_\pm=1$. We construct a spanning family using an explicit positive-energy right soliton and its reflection. M\"uger's classification~\cite{M0} (Theorem~5.2) concerns solitons with prescribed wedge-equivalent restrictions, using Haag duality and wedge split.
\end{remark}

\subsection{Proof roadmap}

Table~\ref{tab:roadmap} locates the six steps of the proof and their precedents.

\begin{table*}[t]
\caption{From local control in a pure phase to ordered scattering channels. Part and section numbers refer to the SM.}
\label{tab:roadmap}
\begin{ruledtabular}
\begin{tabular}{p{0.18\textwidth}p{0.31\textwidth}p{0.46\textwidth}}
Method & Scope and hypotheses & Proof location and principal estimate \\
\hline
Conditional information \& local extension & Selected pure vacuum of $\phi^4_2$ at $h=0$ with gap $m>0$; fixed-distance cross-ratio bound~\cite{G2} and Gaussian channel identity~\cite{I}. & Part~I, Secs.~2--6.3. Soliton net via~\cite{M,M0,R}; modular bound via~\cite{Bo}. Continuum-first precision integrals for conditional mutual information, wedge distance below two at every positive gap, two-filter operator bound~\eqref{eq:prod-est}, 1D Sobolev compactness. \\
Two-sided chart pairing & Gapped 1D local net with erasers, raw slices, and boosts of Part~I; polynomially many tiles per old history. & Part~II, Secs.~3.1--3.4. Common tile spaces follow~\cite{G3} (Sec.~5). Two-width elimination with nonprojective erasers and cutoffs kept in adjoint order, Eq.~\eqref{eq:two-sided}. \\
Full reverse norm & Splitting matrix preserving point data inside each child, normalized in squared sum, with fixed margins. & Part~II, Secs.~4.1--4.4. Classical weights from~\cite{G3} (Lemma~6.5). True Hilbert adjoint $S_L^+ = S_L^*$ bounded by $1+CL^{-1/2}$ on all inputs~\eqref{eq:all-input}, separate from prepared formula~\eqref{eq:prep-adj}; one-split insertion. \\
Separated wave limits & Same local inputs and geometric small motions at bounded total energy per calculation. & Part~II, Sec.~5, Eqs.~(5.1)--(5.9). Convex propagation and chain rule after~\cite{G3} (Secs.~5.7--5.10, Lemma~5.22). Single-grid differentiation before shift expansion~\eqref{eq:diff-step}, seed pairing, embedded point-mass limits~\eqref{eq:one-pt}. \\
Fixed-tree reconstruction & Uniform prepared forward bounds, all-input reverse norm, unit propagation, and finite occupation bound $n_0$. & Part~II, Secs.~6--7, Eqs.~(6.1)--(7.8). Virial and freezing ideas after~\cite{G3} (Sec.~6, Prop.~6.13); channel identity motivated by~\cite{Sk}. Single fixed tree $R_{j+1}=R_j^p$, common prefixes crossing $\le 1$ cut, color-class freezing~\eqref{eq:color-err}. \\
Tightness, spectrum \& ordered channels & Local energy compactness, centered boost bound, reconstruction, limiting stationarity, $\mathbb{Z}_2$ grading. & Part~II, Secs.~7.4--8.3. Spectral argument adapted from~\cite{G3} (Theorem~6.15). Time-shift compactness~\eqref{eq:time-shift-Q} avoiding commutation with total cutoff, singular-measure fiber analysis, even projection~\eqref{eq:grading-omega}--\eqref{eq:probe-flip} and spectral residual~\eqref{eq:spectral-id}.
\end{tabular}
\end{ruledtabular}
\end{table*}

In Part~I (Sec.~\ref{sec:local}), we establish an averaged conditional mutual information (CMI) decay bound in a single pure phase, convert it via the positive time-zero realization into exponential state-norm clustering across spatial buffers (and strict $<2$ distance at every positive separation), construct the local sign-disorder net $D$ with gap $\ge m/2$, prove a two-filter operator bound controlling simultaneous occupation failures on separated intervals, and derive the raw slicing contractions and compact continuous-fiber operators.

In Part~II (Secs.~\ref{sec:adjoint}--\ref{sec:channels}), we work at an arbitrary finite energy budget $y \ge b=m/2$ (taking the union over $y \to \infty$ only at the very end). First, we overcome the $\sqrt{2}$ norm-amplification obstruction of naive chart inverses by defining a single splitting analysis map $S_L$ whose reverse on arbitrary inputs is its true Hilbert adjoint $S_L^*$, controlling cross-grid pairings by two-width collar elimination. Second, we construct translation-intertwining wave operators $\Omega_\pm$ by differentiating moving readouts in a single grid before expanding the boost shift, obtaining an $O(t^{-3/2})$ remainder compatible with convex partition propagation. Third, we induct in energy increments of $b=m/2$: any vector orthogonal to $\Ran\Omega_+$ below $(n+1)b$ has vanishing multi-body readouts and is therefore slow; along a single fixed dyadic tree $R_{j+1}=R_j^p$, a virial telescope forces vanishing relative velocity and stationarity, late-step freezing with color-class orthogonality reconstructs the slow vector at a fixed localization radius, and a time-shift compactness estimate prevents mass loss on arbitrary (possibly singular) momentum measures, placing the slow vector's mass measure on a countable set and closing the induction. Finally, antiunitary time reflection produces $\Omega_-$, and restricting to the even Fock space identifies the physical ordered kink-particle channels and eliminates the residual in~\eqref{eq:spectral-id}.

\section{Local Structure and the Sign-Disorder Extension}
\label{sec:local}

\subsection{Averaged conditional mutual information in a pure phase}

Let $\Falg_D$ denote the $\sigma$-field generated by the Euclidean field restricted to a region $D \subset \mathbb{R}^2$ (including traces on line segments), and use natural logarithms for mutual information. All expectations in this subsection are taken in a \emph{single} pure vacuum $\omega_+$, never in the symmetric mixture.

\begin{proposition}[Averaged pure-phase CMI; Part~I, Sec.~2, Eq.~(2.1)]
\label{prop:cmi}
Let $U, V \subset \mathbb{R}^2$ be unit squares separated by Euclidean distance $d \ge 12$, let $A, B$ be disks of radius $1$ centered on $U, V$, and let $N$ be any finite union of coordinate segments and rectangles (possibly touching $U$ or $V$). In the pure phase $\omega_+$,
\begin{equation}
\begin{aligned} I(\Falg_U;\Falg_V\mid\Falg_N)
&\le C\,\Cov\!\big(X(1_A), X(1_B)\big)^{1/8}\\
&\le C'e^{-md/8}.\end{aligned}
\label{eq:cmi}
\end{equation}
where $X$ denotes the Euclidean field, $m>0$ is the pure-phase mass gap, and the constants depend only on $(\lambda,\mu)$. The same bound extends to countably exhausted pins by martingale convergence.
\end{proposition}

\emph{Derivation and order of limits.}---We begin on a finite Dirichlet lattice of spacing $a>0$ with $0<h\le1$. Goel's fixed-distance cross-ratio bound~\cite{G2} (Lemma~2.2 and Eq.~(9.11)) allows arbitrary additional common pins. At field truncation $M_a=a^{-3/2}$ it gives, after normalization and cutoff removal, a bounded density comparison for separated patches. Part~I, Sec.~2.1 details the use of finite-box moment estimates and conditional limits~\cite{G2} (Lemmas~2.9--2.10). The decay with distance is obtained next.

To bound the conditional mutual information given pins $N$, introduce two independent noisy Gaussian observations of $X$ on the disks $A$ and $B$ with precisions $s \in [0,S]$ and $t \in [0,T]$. Differentiating the conditional mutual information with respect to $s$ and $t$ via the vector Gaussian information--estimation identity of Guo, Shamai, and Verd\'u~\cite{I} (Theorem~2, Eq.~(22); conditioned and differentiated twice in Part~I, Secs.~2.2--2.3) expresses the mixed derivative in terms of the squared posterior covariance $K_{ij} = \Cov_{\mathrm{post}}(X_i, X_j)$ for $i \in A$, $j \in B$. With area measure on the lattice and $K=0$ at pinned sites, the mixed derivative is $\frac12\int_{A\times B}\mathbb E K_{ij}^2\,\dd i\,\dd j$.

Fix a smooth cutoff $\chi$ equal to $1$ near $A$ and supported in a disk disjoint from $B$, and let $G(\cdot, i)$ be the lattice Green function of $-\Delta_a + 1 + s 1_A + t 1_B$ killed on the pinned sites (holes) and outer boundary. Writing $D$ for the unpinned sites and setting $f_i = \chi G(\cdot, i)$, we integrate by parts in the finite-lattice $\phi^4_2$ measure. This eliminates the Gaussian linear and boundary data terms (which are constants under the posterior covariance) and yields, for any functional $F$ supported near $B$ (Part~I, Eq.~(2.5)),
\begin{equation}
\begin{aligned}
\Cov_{\mathrm{post}}(X_i, F) &= \Cov_{\mathrm{post}}(R_i, F), \\
R_i &=-\!\int_D f_i(4\lambda:\!X^3\!:_1+\mu X)\\
&\quad -\!\int_D X[-\Delta_a,\chi]G(\cdot,i).
\end{aligned}
\label{eq:Ri}
\end{equation}
Repeating at $j \in B$ gives $K_{ij} = \Cov_{\mathrm{post}}(R_i, R_j)$ with \emph{deterministic} coefficients inside $R_i, R_j$, even though the Gaussian observations are random. Posterior H\"older inequality followed by averaging over the observations then reduces the estimate to ordinary unconditioned moments (Part~I, Eq.~(2.2)), dominated locally by the fixed-distance cross-ratio bound.

Let $w_s(i)$ be the whole-lattice integral of the Green function with killing $s 1_A$ alone (no holes). By positivity and killing, $\|G(\cdot, i)\|_1 \le w_s(i) \le 1$; interpolating with the logarithmic $L^6$ free bound yields $\|f_i\|_{6/5} \le C w_s(i)^{4/5}$, while subharmonicity and an annular energy test bound the commutator term in $L^2$ by $C w_s(i)$, giving (Part~I, Eq.~(2.6))
\begin{equation}
\|K_{ij}\|_4 \le 2\|R_i\|_8 \|R_j\|_8 \le C w_s(i)^{4/5} w_t(j)^{4/5}.
\label{eq:K4}
\end{equation}
By ferromagnetic covariance comparison $K_{ij} \ge 0$ and $\mathbb{E}K_{ij} \le \Cov(X_i, X_j)$, so $\int_{A\times B}\mathbb{E}K \le D_{AB} := \Cov(X(1_A), X(1_B))$. Splitting $K^2 = K^{1/8} K^{15/8}$ and applying H\"older's inequality first on the probability space (exponents $8$ and $8/7$, since $15/7 < 4$) and then on $A \times B$ gives (Part~I, Eq.~(2.7))
\begin{equation}
\begin{aligned}
\int_{A\times B}\!\mathbb{E}K^2
&\le C D_{AB}^{1/8} \!\left(\int_A w_s^{12/7}\right)^{7/8}\!\left(\int_B w_t^{12/7}\right)^{7/8} \\
&\le C D_{AB}^{1/8} \!\left(\int_A w_s^2 \int_B w_t^2\right)^{3/4}.
\end{aligned}
\label{eq:K2-holder}
\end{equation}
At fixed finite precisions $s,t$, the lattice function $w_s$ converges locally in $L^2$ to the continuum solution of $(-\Delta + 1 + s 1_A) w_s = 1$ in $\mathbb{R}^2$, which by an explicit radial supersolution with $k=\sqrt{1+s}$ satisfies (Part~I, Eq.~(2.8))
\begin{equation}
\int_A w_s^2 \le C (1+s)^{-3/2}.
\label{eq:ws-decay}
\end{equation}
Combining~\eqref{eq:K2-holder} and~\eqref{eq:ws-decay} yields the integrable precision majorant in the continuum $C D_{AB}^{1/8} (1+s)^{-9/8}(1+t)^{-9/8}$.

The order of limits is essential: we take the continuum limit $a \downarrow 0$ at \emph{fixed finite} precisions $S,T$ first (no lattice bound at infinite precision is ever invoked), projecting the noisy observations onto finite smooth subspaces and continuity partitions where conditional data processing holds; next we divide by $\sqrt{S},\sqrt{T}$ and let $S,T \to \infty$ to recover the noiseless smears; then we pass to the infinite-volume pure phase ($\Lambda \uparrow \mathbb{R}^2$, then $h \downarrow 0$) and exhaust the $\sigma$-fields by increasing finite partitions. Rotating the separating axis to Euclidean time applies the pure-phase transfer gap $m$ to $D_{AB}$, proving~\eqref{eq:cmi}.

\subsection{Time-zero realization, wedge clustering, and compactness}

In the positive time-zero coordinate realization of the $t=0$ slice (Part~I, Sec.~3.1), Weyl operators act by multiplicative phases and real shifts on conditional square-root vectors. As verified in Part~II, Sec.~2.1, resolving any compact smooth coordinate fixes the antiunitary row reflection as complex conjugation up to a fiberwise phase, and the finite-box conditional Gaussian shift yields a strictly positive continuous density on compacts so the real vacuum square root has fixed sign.

For two intervals $L, R \subset \mathbb{R}$ separated by a buffer of length $d$ (possibly unbounded half-lines), let $V$ denote the complement of $L \cup R$ on the time-zero line and let $a_L, a_R \subset V$ be collars of length $d/4$ bordering $L, R$, including the outer sides of finite intervals. Comparing the true time-zero row law with the conditionally decoupled law (Part~I, Sec.~3.2, Eq.~(3.1))
\begin{equation}
\pi_V(\dd v)\,\pi(\dd u_L \mid a_L)\,\pi(\dd u_R \mid a_R)
\label{eq:row-decouple}
\end{equation}
incurs relative entropy $I(L; V\setminus a_L \mid a_L) + I(R; L, V\setminus a_R \mid a_R) \le C e^{-cd}$ by summing~\eqref{eq:cmi}. Hellinger control of the conditional square roots together with total-variation decoupling of $(a_L, a_R)$ proves exponential state-norm clustering across $d$ on entangled norm-one tests of the commuting time-zero algebras (Part~I, Sec.~3.2):
\begin{equation}
\|\omega_+ - \omega_+|_{L} \otimes \omega_+|_{R}\| \le C e^{-cd}.
\label{eq:norm-cluster}
\end{equation}
Furthermore, at \emph{every} fixed positive gap $d > 0$ (without requiring large $d$), subdividing nearby tiles and coupling the true conditional square root and the independent exterior-conditioned product square root on a common classical base yields a strictly positive overlap, hence state-norm distance strictly less than $2$ (Part~I, Sec.~3.2). The actual and product states are factorial by duality and factoriality of the gap diamond and wedge marginals. Positive overlap excludes disjointness, giving quasi-equivalence and normal split for every positive separation (Part~I, Sec.~4.2).

Finally, a reflected-cap Euclidean estimate shows that for any bounded interval $X$ and any finite energy $E$, the map $a \mapsto 1_{[0,E]}(H_+) a \Vac_{\mathrm{vac},+}$ is compact on the unit ball of the local algebra $F(X)$ (Part~I, Secs.~3.3, 4.3). Because $\omega_+$ and $\omega_-$ agree on the sign-even subalgebra $A = F^\theta$, spatial averages of any fixed sign-even almost-local observable converge to the common vacuum value in norm after compression on both sides to any fixed energy band (Part~I, Eq.~(3.3)).

\subsection{Local sign-disorder extension and half-gap bound}

Write $A = F^\theta$ for the sign-even subnet of $F$. In the auxiliary massive \emph{free} time-zero representation, M\"uger~\cite{M} (Sec.~2, Eq.~(2.8)) constructs via the canonical split an involutive, sign-invariant unitary $u_I$ localized in the right wedge starting at the left endpoint of a bounded interval $I$, implementing the sign flip $\theta$ to the right of $I$ and the identity to the left. For disjoint $I, J$, $u_I$ and $u_J$ commute, and $u_I u_J$ is sign-even and localized in the bounded convex hull of $I \cup J$. By time-zero local Fock equivalence, the adjoint actions $\rho_I = \Ad(u_I)$ transfer cleanly to bounded local algebras of the interacting theory, obeying $\rho_I^2 = 1$ and $\rho_I \rho_J = \Ad(u_I u_J)$ with Haag duality and positive-energy Poincar\'e covariance~\cite{M} (Lemmas~4.1--4.3, Theorems~3.11, 3.14, and~4.4).

Fixing a reference interval $I_0$ and writing $\rho = \rho_{I_0}$ (suppressing $\pi_+$), define on $\Ksp = \Hil_+ \oplus \Hil_+$ the extended local net $D(I)$ generated by $\pi(A(I))$ and the disorder operator $W_I$ (Part~I, Sec.~4.1, Eq.~(4.1)):
\begin{equation}
\begin{gathered}\pi(a)=\mathrm{diag}(a,\rho(a)),\quad
W=\begin{pmatrix}0&1\\1&0\end{pmatrix},\\
W_I = \pi(u_I u_{I_0}) W,\end{gathered}
\label{eq:ext-net}
\end{equation}
with $\mathbb{Z}_2$ grading $Z = \mathrm{diag}(1,-1)$ and single vacuum $\Vac = (\Vac_{\mathrm{vac},+}, 0)$. The even block is the physical $+$ Hilbert space $\Hil_+$; the odd block carries the right-soliton representation $\rho$. On each exterior half-line, multiplying odd operators by a distant odd order test of nonzero mean and using weak clustering shows that $\pi_+(A)$ generates the full wedge algebra of $F$ weakly, while order-parameter tests translated to opposite infinities separate $\pi_+$ and $\pi_+ \circ \rho$, so $D$ is irreducible and $\Vac$ is cyclic. Adjusting the boost cocycle phase so that $V_g = U_\rho(g) U(g)^*$ satisfies $\rho(V_g) = V_g^*$ eliminates any phase ambiguity in the odd field and verifies Poincar\'e covariance and spacelike locality of $D$ (Part~I, Sec.~4.1; cf.~\cite{R}, Propositions~2, 3, and~7 for crossed-product and dual-net structure, though here only even sign dressings enter).

Let $S_o$ be the joint energy-momentum spectrum on the odd subspace $\{Z=-1\} \subset \Ksp$. Smearing two odd almost-local operators with compact spectral transfers near $p_1, p_2 \in S_o$ and translating one far to the right yields an even product whose squared norm on $\Vac$ factorizes by locality and even clustering, proving (Part~I, Eq.~(4.2))
\begin{equation}
S_o + S_o \subset \Sp(H_+, P_+).
\label{eq:odd-add}
\end{equation}
Local odd two-point functions vanish at spatial infinity by the order test (Part~I, Sec.~4.2), ruling out an odd translation-invariant vector. Together with~\eqref{eq:odd-add}, $2p \in \Sp(H_+, P_+)$ for all $p \in S_o$ excludes accumulation at zero and establishes a lower bound on the extended mass gap (cf.~\cite{S0}, Sec.~6):
\begin{equation}
b := b_0 = \frac{m}{2} > 0, \qquad \Sp(M|_{\Ksp \ominus \mathbb{C}\Vac}) \subset [b, \infty).
\label{eq:half-gap}
\end{equation}
Equation~\eqref{eq:half-gap} bounds the spectrum from below; existence of a wall mass eigenvalue follows later from exhaustion.

\subsection{Two-filter product bound, raw slices, and modular compactness}

We now work inside the extended local net $(\Ksp, D, \Vac, Z)$ with generators $H, P, K$ obeying $\ii[H,K] = P$. By wedge split and clustering, exchanges $S_x(r)$ between replicated copies of $\Ksp$ across a transition buffer of width $r$ near $x$ leave the product vacuum invariant up to $O(e^{-cr})$ (Part~I, Sec.~4.2, Eq.~(4.3)). However, a unitary with small \emph{vacuum} error need not have small energy transfer on an arbitrary bounded-energy vector. Part~I, Sec.~5.1 resolves this via a two-filter operator estimate.

\begin{proposition}[Separated-operator bound; Part~I, Eq.~(5.1)]
\label{prop:prod}
Fix $E > 0$ and an integer $q$ with $q b_0 > E$. Let $B_1, \dots, B_q$ be contractions localized in $q$ ordered intervals at mutual distances at least $d$, and let $P_E = 1_{[0,E]}(H)$. Then
\begin{equation}
\left\| \Big(\prod_{j=1}^q B_j\Big)P_E \right\|
\le C \left(\sum_{j=1}^q \|B_j \Vac\| + e^{-c d^{1/4}}\right),
\label{eq:prod-est}
\end{equation}
with no upper bound on the lengths of the intervals.
\end{proposition}

\emph{Proof mechanism.}---Choose $\eta > 0$ with $E + 3\eta < q b_0$, introduce $q$ copies of $\Ksp$ with vacuum-insertion isometry $i : \Ksp \to \Ksp^{\otimes q}$, and smear each swap $S_{x_j}(r)$ in time against a normalized nonnegative time weight $f$ (a squared inverse Fourier transform of a real even Gevrey-2 bump) with $\mathrm{supp}\,\widehat{f} \subset [-\eta/q, \eta/q]$ and $f(u) \le C e^{-c\sqrt{|u|}}$ to form contractions $V_j = \int f(u)\alpha_u(S_{x_j}(r))\,\dd u$ and $V = V_1 \cdots V_{q-1}$. Put $B=\prod_j B_j$. Fixing $r$ large \emph{before} sending $d \to \infty$, $V$ moves $B_j$ to factor $j$ up to $C e^{-c\sqrt{d}}$; since $V i P_{E+\eta}$ has total energy $\le E+2\eta < qb_0$, at least one factor is in the vacuum on every nonzero component, giving (Part~I, Eq.~(5.2))
\begin{equation}
\|V i B P_{E+\eta}\| \le C\sum_{j=1}^q \|B_j \Vac\| + C e^{-c\sqrt{d}}.
\label{eq:ViB}
\end{equation}
To invert the routing on bounded-energy inputs, average $i^* V^* V i$ over independent middle windows of width $d/4$ to obtain $0 \le M \le 1$. Writing $D_j = 1 - V_j^* V_j$ and telescoping $1 - V^* V$, the compressed defect $i^* D_j i$ is a \emph{fixed} sign-even almost-local observable at fixed $r$ and $E$ with vacuum mean $O(e^{-cr})$. Uniform convergence of its spatial averages at fixed energy $E + 2\eta$ (Part~I, Eq.~(3.3)) yields, for large fixed $r$ and then large $d$ (Part~I, Eq.~(5.3)),
\begin{equation}
\|P_{E+2\eta}(1 - M) P_{E+2\eta}\| < \tfrac{1}{16}.
\label{eq:M-defect}
\end{equation}
Crucially, the observable averaged here never has a growing localization radius. Applying a second, narrower time average $M_d$ with Fourier support in $[-d^{-1/2}, d^{-1/2}]$ preserves $\|(1-M_d)P_{E+2\eta}\| \le 1/4$ while restricting upward energy transfer to $d^{-1/2}$. Expanding $1 = \sum_{k=0}^{n-1} M_d(1-M_d)^k + (1-M_d)^n$ with $n = \lfloor \eta \sqrt{d}\rfloor$ and intertwining $B$ back through $M_d$ yields~\eqref{eq:prod-est}.

Slicing these swaps produces four concrete local tools used throughout Part~II (summarized in Part~II, Sec.~2.1; derived in Part~I, Secs.~5.2 and~6.1--6.3):
\begin{enumerate}
\item \emph{Preparation projections $E_X$ and collar erasers $Q_A$:} For a union $X$ of $n$ intervals, $E_X$ is an orthogonal projection fixing $\Vac$ whose range is prepared inside the $Cr$-enlargement $X^{Cr}$ with creator norm $\le C$ times vector norm (independent of $n$ in a single row), and which fixes preparations in $X$ up to $C n^C e^{-cr}$ times cost. The self-adjoint contraction $Q_A = Q_A^*$ (Part~I, Eq.~(5.4)) erases preparations inside trimmed collars $A$ and fixes preparations separated from $A$ by $Cr$, up to the same error.
\item \emph{Grid-failure operator bound:} For sufficiently many ($q$) translated grids with $n$ grid points in total, of spacing $\ell$ with distinct offsets separated by a fixed fraction of $\ell$ and collar width $o(\ell) \gg r$, the ordered product of failures $(1 - Q_{A_j})$ on $P_E$ satisfies (Part~I, Eqs.~(5.1)--(5.5); Part~II, Eq.~(2.1))
\begin{equation}
\|(1-Q_{A_q})\cdots(1-Q_{A_1})P_E\|\le C(1+n)^C\big(e^{-cr}+e^{-c\ell^{1/4}}\big),
\label{eq:grid-fail}
\end{equation}
an operator estimate rather than a vacuum probability.
\item \emph{Raw gluing and slicing contractions:} On disjoint enlarged exchange regions covering cores $A_j$, taking a blank copy $0$ and $k$ input copies defines contractions (Part~I, Sec.~6.1, Eq.~(6.1))
\begin{equation}
J^0 x = (1 \otimes \langle\Vac^{\otimes k}|)\!\left(\prod_j U_{A_j}^{0j}\right)\!(\Vac \otimes x),
\quad \iota^0 = (J^0)^*.
\label{eq:raw-slice}
\end{equation}
By normality on the spatial tensor product, $J^0$ and $\iota^0$ transfer arbitrary entangled local creators between copy $0$ and the separate copies up to $C n^C e^{-cr}$ times creator norm, without requiring projective tensor norm estimates.
\item \emph{Modular boost bound and compact continuous fibers:} Borchers' half-sided modular commutation relations and Tomita strip~\cite{Bo} give a centered boost bound on preparations in $B(0, \rho)$ (Part~I, Sec.~6.2, Eq.~(6.2)). In the Wigner realization $\Ksp \ominus \mathbb{C}\Vac = L^2(\dd p; \mathfrak{h})$ with $K = \pm \ii(\omega \partial_p + p/(2\omega))$, the operator $A_\rho = \phi_*(H) E_{0,\rho}$ (for a compact Gevrey cutoff $\phi_*$ vanishing near the vacuum) is compact and satisfies $\|K A_\rho\| < \infty$ at fixed $\rho$, hence maps boundedly into $H^1(\dd p; \mathfrak{h})$. By the one-dimensional Sobolev embedding, point evaluation $A_\rho(p)$ is norm-continuous and compact, and Plancherel's theorem yields (Part~I, Sec.~6.3, Eq.~(6.3))
\begin{equation}
T_\rho = \int U(x) A_\rho A_\rho^* U(x)^*\,\dd x,
\; T_\rho(p) = 2\pi A_\rho(p) A_\rho(p)^*,
\label{eq:Trho}
\end{equation}
replacing~\cite{G3} (Lemmas~6.1--6.2) with a compact continuous-fiber operator.
\end{enumerate}

\section{True-Adjoint Splitting and Two-Sided Chart Pairing}
\label{sec:adjoint}

\subsection{Overlapping ranges and parameter hierarchy}

A decisive technical subtlety arises when inverting multiscale spatial decompositions (Part~II, Sec.~1). Suppose two overlapping chart assignments identify orthogonal input slots with the same occupied output space by the identity; summing their individual inverses has operator norm $\sqrt{2}$, which over $n$ splitting levels amplifies exponentially as $2^{n/2}$. Even an exact inverse on each chart cannot prevent this amplification when two assignments compete for the same tile set.

We eliminate this obstruction by defining \emph{one} analysis map $S_L$ and taking its reverse on the entire output direct sum to be its genuine Hilbert adjoint $S_L^+ = S_L^*$. A separate local formula for the reverse is proved via cross-grid pairing only on prepared families, never summed independently to define an inverse.

The dynamics at any fixed finite energy budget $y \ge b = m/2$ is governed by a simultaneous hierarchy of radii, margins, and counts (Part~II, Sec.~2.2). Keep at most $n_0 = \lfloor 10y/b\rfloor + 1$ occupied rows, with working spectral cutoffs strictly below $9y$, and set the integer exponent
\begin{equation}
p = 16(n_0 + 1).
\label{eq:p-def}
\end{equation}
Occupied rows are projected orthogonal to the vacuum by $\Pi$ (applied \emph{after} any erasure $Q_A$, since an eraser need not preserve $\Vac$ exactly). At resolution scale $L$, parent intervals may have radii up to $C L^{8p}$ with arbitrary centers, and each history has at most $n_0$ parents, so the number of tiles, occupied subsets, refinements, and position labels per old history is bounded by a fixed power of $L$ (while the total number of old histories is unrestricted). Set (Part~II, Eq.~(2.2))
\begin{equation}
\begin{gathered}
w_L=L^{1/4},\quad \alpha=1/(1000p),\quad r_L=L^\alpha,\\
d_L=L^{3\alpha},\qquad h_L=1/\log L,
\end{gathered}
\label{eq:margins}
\end{equation}
where $w_L$ is the collar half-width, $r_L$ the swap buffer, $d_L$ the motion/enlargement margin, and $h_L$ the energy-plateau transition width. Whenever two scales $l, L$ are compared, they satisfy $l \le L \le C l^{4p}$, ensuring that any fixed number of support losses $O(d_L)$ fits strictly inside $o(w_l)$. Grids have spacing $\epsilon L$ with $\epsilon > 0$ chosen sufficiently small after fixing symbol cutoffs. Throughout, $\Res_l$ denotes a norm error $O_N(l^{-N})$ for every $N \ge 1$, uniform in centers, cells, and histories, which automatically absorbs any polynomial factor at either scale $l$ or $L$.

\subsection{Chart assembly and two-width elimination}

Within a single grid $G$ of tiles at scale $L$, phase-space symbols of the row generators $(e, p', k)$ (energy, momentum, and rescaled centered boost $k=(K-zH)/L$ for tile center $z$, with position $x=z+Lk/e$) are quantized via raw slicing and gluing maps $F_G, R_G$ with uniform polynomial (in fact constant) bounds on energy-cut bands and an $O(L^{-1/2})$ symbol product rule (Part~II, Secs.~3.1--3.3, Eqs.~(3.1)--(3.9), adapting~\cite{G3}, Sec.~5). A symbol is unchanged under merging nearby points in one row by adding $(e,p',ex)$; a routing that separates such points has zero amplitude.

To assemble $q$ translated grids $G_1, \dots, G_q$ into a partition of unity on occupied states of energy $\le a$, form the linear resolution (Part~II, Sec.~3.4, Eq.~(3.10))
\begin{equation}
D_j v = \Pi c_{a,L}(H) Q_{G_j}(1 - Q_{G_{j-1}})\cdots(1 - Q_{G_1}) v,
\label{eq:Dj}
\end{equation}
where $c_{a,L}$ is a smooth energy cutoff with plateau up to $a$ and transition width $h_L$. By~\eqref{eq:grid-fail}, $\sum_{j=1}^q D_j v = v + \Res_L$, and the assembled working forward and local reverse maps are $F v = \sum_j F_{G_j} D_j v$ and $R d = \sum_j R_{G_j} D_j d$.

The heart of Part~II, Sec.~3.4 is pairing two distinct charts $G$ and $H'$ (possibly at different scales $l, L$ with $l \le L \le C l^{4p}$) when the erasers $Q$ are nonprojective and energy cutoffs do not commute with erasers. Let $v$ be good for grid $G$ and $d$ be good for grid $H'$, with empty collars of half-widths at least $w_G/2$ and $w_{H'}/2$, respectively. Erase each grid's narrower collar on the \emph{opposite} argument (Part~II, Eq.~(3.11), where $w$ denotes the respective width on each grid):
\begin{equation}
d'=\Pi c_{a',L}(H_o) Q^o_{G, w_G/4} d,
\quad
v'=\Pi c_{a',L}(H_i) Q^i_{H', w_{H'}/4} v,
\label{eq:two-width}
\end{equation}
with auxiliary plateau $a'$ above both arguments and one application of Part~II, Eq.~(3.7), by a margin $10 h_l$. Both $d'$ and $v'$ are now simultaneously good for $G$ and $H'$ with widths at least one fifth of the respective nominal widths, so on the common trimmed tiles both arguments transport into one shared tensor space. Crucially, whenever an adjoint eraser is moved past an energy plateau, the cutoff must remain in \emph{adjoint order} $Q c_{a',L} \Pi$ acting on a vector $r$ that retains the wider original collar, while the cutoff $c_{a',L}\Pi$ is removed on the original low-energy occupied vector $x$:
\begin{equation}
\langle \Pi c Q x, r \rangle
= \langle x, Q c \Pi r \rangle
= \langle x, c \Pi r \rangle + \Res_l
= \langle x, r \rangle + \Res_l.
\label{eq:adj-order}
\end{equation}
Because $R_{H'} d'$ retains the \emph{original} $H'$ collar of $d$ less $O(d_L)$ and $F_G v'$ retains the \emph{original} $G$ collar of $v$ less $O(d_L)$, neither $Q_{G,w_G/4}$ nor $Q_{H',w_{H'}/4}$ is ever required to fix its own range, nor is $c_{a',L}$ required to equal $1$ on $R_{H'} d'$ or $F_G v'$. Chaining~\eqref{eq:adj-order} with single-chart adjointness and common-grid equality yields, up to $\Res_l$ at every step (Part~II, Eq.~(3.12)),
\begin{equation}
\begin{aligned}
\langle d, F_G v\rangle
&= \langle d', F_G v\rangle = \langle R_G d', v\rangle = \langle R_{H'} d', v\rangle \\
&= \langle R_{H'} d', v'\rangle = \langle d', F_{H'} v'\rangle = \langle d', F_G v'\rangle \\
&= \langle d, F_G v'\rangle = \langle d, F_{H'} v'\rangle = \langle R_{H'} d, v'\rangle \\
&= \langle R_{H'} d, v\rangle.
\end{aligned}
\label{eq:two-sided}
\end{equation}
Summing~\eqref{eq:two-sided} over $D_j v$ and $D_k d$ across the fixed number of charts gives the assembled bilinear error (Part~II, Eq.~(3.13))
\begin{equation}
\begin{aligned} &C_N l^{-N} \sum_h \!\Big(\sum_j q_{hj}^2\Big)^{1/2}\!\Big(\sum_{k,\beta} q_{hk\beta}^2\Big)^{1/2}\\
&\qquad\le C'_N l^{-N}\|q_v\|_2\|q_d\|_2,\end{aligned}
\label{eq:bilinear-err}
\end{equation}
where $\beta$ indexes new row counts and center labels, and $\|q_v\|_2, \|q_d\|_2$ are the $\ell^2$ history preparation bounds. Thus $\langle d, F v\rangle = \langle R d, v\rangle + \Res_l$ on prepared families independently of chart assignments. Importantly, the leading squared-norm calculation sums the chart pieces $\sum_j D_j = 1 + \Res_l$ \emph{before} squaring, charging the finite chart count $q$ solely on error terms.

\subsection{All-input adjoint norm versus prepared-family estimates}

To split configurations at scale $L$, equip the working splitting map $F_L^{\mathrm{sp}}$ with classical spatial-clustering amplitudes (adapted from~\cite{G3}, Lemma~6.5) whose squares sum identically to $1$ over partitions, center labels, numbering factorials, and normalized auxiliary marks recording well-separated supports (Part~II, Secs.~4.1 and 4.4). For each old history $h$ with parent support radius $B$, choose an enlarged first window $X$ of radius $B + K_0 L$ (or a fixed multiple of the parent radius), define the input contraction $P_h^{\mathrm{in}}$, and set (Part~II, Sec.~4.2, Eq.~(4.6))
\begin{equation}
\begin{aligned}
P_h^{\mathrm{in}} &= \Pi c_{5y,L}(H_{\mathrm{tot}}) E_X, \qquad
(S_L)_h = F_L^{\mathrm{sp}} P_h^{\mathrm{in}}, \\
S_L &= \bigoplus_h (S_L)_h, \qquad\qquad\;\;
S_L^+ = S_L^*.
\end{aligned}
\label{eq:SL-def}
\end{equation}
The operational energy plateaux inside $F_L^{\mathrm{sp}}$ step upward as $5y+2h_L$, $5y+4h_L$, and $5y+8h_L$, and raising plateaux above the input energy plus slack changes assembled outputs on prepared vectors only by $\Res_L$.

We distinguish sharply between the \emph{all-input adjoint norm} and the \emph{prepared-family local reverse}:
\begin{enumerate}
\item \emph{Arbitrary inputs (Part~II, Eq.~(4.7)):} For \emph{any} vector $u = \bigoplus_h u_h$ in the input direct sum, the initial contraction $P_h^{\mathrm{in}}$ produces a preparation of cost $\le C\|u_h\|$ inside $X^{O(d_L)}$ in every history. Combining the squared partition identity with the chart pairing~\eqref{eq:two-sided} with $d = F_L^{\mathrm{sp}} P_h^{\mathrm{in}} u_h$ (Part~II, Eq.~(4.5)) controls cross terms from distinct charts and proves
\begin{equation}
\|S_L^*\| = \|S_L\| \le 1 + C L^{-1/2}
\label{eq:all-input}
\end{equation}
on the \emph{entire} Hilbert direct sum, including arbitrary superpositions of distinct label assignments to the same physical tiles, with no support hypothesis on the input to $S_L^*$.
\item \emph{Prepared families (Part~II, Eqs.~(4.8)--(4.9)):} Conversely, if $d$ is a prepared output family of energy $\le 6y$ inside the working windows with preparation bound $q_d$, testing~\eqref{eq:bilinear-err} against $P_h^{\mathrm{in}} u_h$ yields the separate local adjoint formula
\begin{equation}
\Big\| S_L^* d - \bigoplus_h E_X c_{5y,L}(H_{\mathrm{tot}}) \Pi (R_L^{\mathrm{sp}} d)_h \Big\|
\le C_N L^{-N} q_d,
\label{eq:prep-adj}
\end{equation}
with the input window projection retained in its adjoint order. In particular, for any $v$ prepared inside the first window by margin $\ge L^{1/3}$ at energy $<4y$, both $P_h^{\mathrm{in}}$ and its adjoint fix $v$ up to $\Res_L$, yielding the approximate left-inverse bound
\begin{equation}
\|S_L^* S_L v - v\| \le C L^{-1/2} q_v.
\label{eq:left-inv}
\end{equation}
\end{enumerate}

Finally, comparing a scalar observation $g$ at a finer scale $l$ before and after a split at scale $L$ ($l \le L \le C l^{4p}$) while preserving the original resolution of the splitting amplitudes under subdivision produces the one-split insertion estimate of Part~II, Sec.~4.3, Eq.~(4.11), whose error sums in squared norm inside each old history.

\section{Moving Readouts, Propagation, and Wave Operators}
\label{sec:wave}

\subsection{Differentiating in a single grid}

For time-dependent scattering observations at $L = t$, let $A_t(f)$ and $B_t(\bar{f})$ denote the moving forward and reverse readout operators associated with a smooth symbol $f$ supported on separated velocity groups in the class of Part~II, Sec.~5.3, acting between input and output row lists with Hamiltonians $H_i$ and $H_o$, and put (Part~II, Sec.~5.2)
\begin{equation}
X_t = e^{\ii t H_o} A_t(f) e^{-\ii t H_i},
\qquad
Y_t = e^{\ii t H_i} B_t(\bar{f}) e^{-\ii t H_o}.
\label{eq:XtYt}
\end{equation}
The unit time shift must pass through the raw maps before the symbol product estimate is used. A product error of order $t^{-1/2}$ is summable only after multiplication by the increment scale $1/(t+1)$.

Decompose a controlled state $u_t = e^{-\ii t H_i} u$ \emph{once} at time $t$ via~\eqref{eq:Dj}. Propagating each chart piece by one unit of time preserves goodness in the \emph{same} physical grid with at most $O(d_t)$ collar loss, so at time $t+1$ chart independence permits evaluating $A_{t+1}(f)$ in that same grid up to $\Res_t$. Inside that grid, the exact Lorentz boost law $\ii[H,K] = P$ shifts the rescaled coordinate $k=K/t$ in uncentered coordinates linearly to (Part~II, Sec.~4.4, Eq.~(4.12); Sec.~5.2)
\begin{equation}
k \longmapsto k + \frac{p' - k}{t + 1},
\label{eq:boost-shift}
\end{equation}
with no nonlinear product rule invoked. Defining the velocity-deviation derivative $D = \sum_i (p'_i - k_i)\partial_{k_i}$, Taylor's remainder for $f$ has all symbol seminorms $O(t^{-2})$ on the working compact, and inserting this difference symbol into the chart norm bound gives directly (Part~II, Eq.~(5.2))
\begin{equation}
(X_{t+1} - X_t) u = \frac{1}{t+1} e^{\ii t H_o} A_t(D f) u_t + O(t^{-3/2}),
\label{eq:diff-step}
\end{equation}
and analogously for $Y_t$ with $D\bar{f}$. Only the leading $(t+1)^{-1}$ coefficient now requires the $O(t^{-1/2})$ product approximation, keeping the total error strictly summable as $O(t^{-3/2})$. The identical single-grid comparison applies for fractional increments $\tau \in [0,1]$ and fixed spatial translations.

\subsection{Convex partition propagation and strong convergence}

Following~\cite{G3} (Secs.~5.7--5.9), we control the weighted time integral of velocity deviations $\eta = p' - k$ using a smoothed convex maximum over partitions $a$ of the occupied clusters at a finite list of resolutions $\epsilon$ (Part~II, Sec.~5.3, Eqs.~(5.3)--(5.4)):
\begin{equation}
u_a = \sum_{C \in a} \frac{k_C^2}{e_C} - \epsilon^2 \#a,
\qquad
R_\sigma = \sum_\epsilon \mathbb{E} \max_a (u_a + \sigma \epsilon^2 h_a),
\label{eq:Rsigma}
\end{equation}
where $h_a \in [-1,1]$ are independent smooth random noises attached to partitions. Calling a partition $\sigma$-active if its unperturbed score lies within $2\sigma\epsilon^2$ of the maximum and letting $|\eta|_\sigma^2$ denote the sum of $|\eta_C|^2$ over all active groups across the listed resolutions, we take readouts with $|\partial_\eta^j f|\le C_j |\eta|_\sigma^j$ on the controlled compact. These include the smoothed group gates used below. With the direction held fixed in differentiation, convexity and local activity yield
\begin{equation}
\partial_\eta^2 R_{2\sigma} \ge c |\eta|_\sigma^2,
\qquad
|\partial_\eta^j R_\sigma| \le C_j |\eta|_\sigma^j.
\label{eq:convex-prop}
\end{equation}
Set $s_t=(\partial_\eta^2 R_{2\sigma}+t^{-d/4})^{1/2}$ with the small derivative exponent $d$ of Part~II, Sec.~3.1. A convex propagation estimate bounds the time sum of the scalar expectations of $s_t$ weighted by $1/t$ (Part~II, Eq.~(5.5)). Factoring $Df=\sqrt{s_t}(Df/s_t)\sqrt{s_t}$ in the pairing and applying Cauchy--Schwarz gives the two-sided bound (Part~II, Eqs.~(5.6)--(5.7)). The sum $\sum_{t\ge T}|\langle w,(X_{t+1}-X_t)u\rangle|$ tends to zero for fixed controlled input $u$, uniformly over test seeds $w$ prepared at $T$ with common bounds.

To deduce strong convergence of $X_t u$ (and similarly $Y_t v$), approximate $X_T u$ in norm by a controlled seed $w$ with $\|w - X_T u\| = o(1)$. Crucially, the small residual $w - X_T u$ is paired \emph{once} against the uniformly bounded endpoint difference $(X_t - X_T)u$, never against the absolute sum of increments, giving $\sup_{t \ge T} |\langle X_T u, (X_t - X_T) u\rangle| \to 0$. Meanwhile, $\|X_t u\|^2$ equals the scalar expectation $[|f|^2]_{u,t} + O(t^{-1/2})$ by~\eqref{eq:two-sided} and the symbol product rule, which converges by the scalar version of the paired propagation estimate. Thus $X_t u$ and $Y_t v$ are strongly Cauchy along integers, and $\tau \in [0,1]$ extends the limits to all real $t \to +\infty$, yielding mutually adjoint limits $W_f$ and $W_f^*$ on each energy band that are consistent as the budget $y$ is raised (Part~II, Sec.~5.4). Fixed spatial and temporal translations change symbols only by $O(1/t)$, so $W_f$ and $W_f^*$ intertwine space and time translations and preserve total spectral support.

\subsection{Mass eigenvectors, wave isometry, and composition}

First take a packet $\psi$ of compact momentum support in an eigenspace of the invariant mass operator $M$ in $\Ksp$ with positive mass $a_m > 0$, and let $\chi_P$ be a smooth momentum cutoff equal to one on its support. Then $e^{-\ii t H}\psi = e^{-\ii t \sqrt{a_m^2 + P^2}}\psi$. Approximate $\psi$ in norm by a local smooth-cutoff vector $u$ of bounded momentum, and apply the free propagator $F_t = e^{-\ii t \sqrt{a_m^2 + P^2}}\chi_P(P)$. Charging the error $\|e^{-\ii t H}\psi - F_t u\| \le \|\psi - u\|$ \emph{once} outside the spatial Fourier integral, $F_t u$ decomposes into spatial translates with polynomial $L^1$ weight and $\Res_t$ tail beyond $Ct$. Each translate is prepared in a ball of radius $t^{1/2}$, occupying a single tile of a centered grid, where the observation agrees up to $\Res_t$ with the one-point quantization. Undoing the time evolution shifts $K/t$ to $K/t + P$ and yields strong convergence to $f_{\mathrm{one}}(H, P, P)$ by dominated convergence; repeating independently on factorized products gives (Part~II, Sec.~5.4, Eq.~(5.8))
\begin{equation}
\mathcal{O}_t^{(n)}(g) e^{-\ii t H^{(n)}} x
= e^{-\ii t H^{(n)}} g\big((H_i, P_i, P_i)_i\big) x + o(1),
\label{eq:one-pt}
\end{equation}
where $H^{(n)} = \sum_{i=1}^n H_i$. Norm approximation extends the result to all mass eigenvectors, including embedded shells.

For wave packets in $\mathfrak{p}$ with disjoint compact velocity supports, choosing a separated readout equal to $1$ on their one-point configurations identifies the $t \to +\infty$ limit of localized packet products with $W_f^*$. Raw exchanges preserve norms on separated preparations, and shrinking velocity partitions (using absolute continuity of the one-body rapidity measure) establishes orthogonality for unmatched velocity intervals and the Fock inner product for matching permutations. This constructs a translation-intertwining isometry
\begin{equation}
\Omega_+ : \Gamma_s(\mathfrak{p}) \longrightarrow \Ksp,
\qquad \mathcal{R} := \Ran\,\Omega_+.
\label{eq:omega-plus}
\end{equation}

Finally, we verify the chain-rule range inclusion (adapting~\cite{G3}, Lemma~5.22): $W_f^*$ maps finite-energy products of occupied vectors in $\mathcal{R}$ back into $\mathcal{R}$. Given separated packet families inside parent intervals $D_j$, apply one-row velocity gates (via~\eqref{eq:one-pt}) to replace $x_t = e^{-\ii t H^{(n)}} x$ by prepared interior vectors $x'_t$ at cost $o(1)$ in norm. Letting $J_{\mathrm{sub},t}$ glue packet intervals into their separate parents and $J_{\mathrm{all},t}$ glue them directly into one row, working in a grid finer than all inter-packet gaps reduces the reverse readout to a single scalar pullback $g$ of $\bar{f}^\times$ (Part~II, Eq.~(5.9)):
\begin{equation}
B_t(\bar{f}) J_{\mathrm{sub},t} x'_t
= J_{\mathrm{all},t} \mathcal{O}_t^{(n)}(g) x'_t + \Res_t.
\label{eq:chain-rule}
\end{equation}
Replacing $x'_t$ by $x_t$ at cost $o(1)$ and applying~\eqref{eq:one-pt} shows that the limit lies in the closure of separated packet tensors, even when distinct parents initially have overlapping velocity distributions.

\section{Slow Complement, Fixed-Tree Reconstruction, and Spectral Exhaustion}
\label{sec:exhaustion}

\subsection{Reduction to slow vectors and the single fixed tree}

We prove $\mathcal{R} = \Ksp$ by induction on energy in increments of $b = m/2$, showing $\mathcal{R} \supset 1_{[0, nb)}(H)\Ksp$ for every integer $n \ge 1$. For $n = 1$, the mass gap~\eqref{eq:half-gap} leaves only $\mathbb{C}\Vac \subset \mathcal{R}$. Assuming the claim for $n$, take any normalized vector $u \in 1_{[0,(n+1)b)}(H)\Ksp\cap\mathcal{R}^\perp$ and choose the energy budget $y \ge (n+1)b$. For any separated readout $W_f$ into $k \ge 2$ occupied rows, every row carries energy $\ge b$, so each row's energy lies strictly below $nb$ and therefore belongs to $\mathcal{R}$ by the induction hypothesis. By the chain rule~\eqref{eq:chain-rule}, $W_f^* W_f u \in \mathcal{R}$; since $u \perp \mathcal{R}$, it follows that $W_f u = 0$ for every multi-row separated readout. Testing a finite family of partitions (Part~II, Sec.~6.1) implies that $u$ is \emph{slow}: at late times $t$, its observed spatial diameter divided by $t$ vanishes in norm outside any neighborhood of zero.

Choose unit-bounded dense local smooth-cutoff approximants $u^{(\nu)}$ of $u$ with energies below $2y$, set $v(t) = e^{-\ii t H} u^{(\nu)}$, and time-average over $0 \le t \le T$. Fix once and for all a sufficiently large dyadic scale $R_0$, and define a \emph{single} dyadic splitting tree (Part~II, Sec.~6.2, Eqs.~(6.1)--(6.2))
\begin{equation}
R_{j+1} = R_j^p, \qquad \lambda_j = R_j^{1/3},
\label{eq:tree-scales}
\end{equation}
with $N = N(T)$ maximal such that $\lambda_N \le T$, and iterated splitting maps
\begin{equation}
V_{N+1} = 1, \qquad V_j = S_{R_j} V_{j+1} \qquad (j = N, \dots, 0).
\label{eq:Vj-def}
\end{equation}
Crucially, the tree and parent windows (radius $K_1 R_{j+1}$ at level $j < N$, root radius $CT$) never depend on where reconstruction will stop. At any observation scale $l$, we evaluate observations using precisely the prefix of cuts with $\lambda_j = R_j^{1/3} > l$. Consequently, comparing adjacent dyadic observation scales crosses at most \emph{one} cut (controlled by the one-split insertion estimate of Part~II, Eq.~(4.11)), and at $l = R_j$ the prefix stops immediately before the cut $S_{R_j}$ producing the level-$j$ rows $w_j(t) = V_j v(t)$. This simplifies the variable-sequence comparisons of~\cite{G3} (Lemma~6.11) while keeping all cell counts polynomial in the local scale and letting the tree depth $N(T) \to \infty$. Tracking energy edges $2y + C\sum_{s\ge j} h_{R_s} < 3y$ and transporting errors down the tree via the all-input norm~\eqref{eq:all-input} bounds cumulative localization errors at every depth $j$ uniformly by $O_M(R_j^{-M})$ (Part~II, Eqs.~(6.3)--(6.3a)).

\subsection{Virial telescope and limiting stationarity}
For positions $x_i$ and velocities $v_i=p'_i/e_i$, let $e_C,x_C,v_C$ denote group energies and energy-weighted centers and velocities. A bar denotes the whole list. For each partition $a$ let $p_a^l$ be the probability of maximizing the score
\begin{equation*}
\sum_{C\in a} e_C|x_C-\bar x|^2-l^2\#a+\sigma l^2\sum_{C\in a}\xi_C,
\end{equation*}
where the smooth independent noises $\xi_C$ now index subsets (Part~II, Sec.~4.1). Denote the expected maximum by $F_l$, put $\varphi_l=\sum_i v_i\partial_{x_i}F_l$ and $q_l=\sum_a p_a^l\sum_{C\in a} e_C |v_C-\bar v|^2$. We write $[g]_l(v)$ for the real expectation of the scalar observation after applying the prefix for $l$ (Part~II, Eq.~(6.4)).

Adapting the virial telescope of~\cite{G3} (Proposition~6.13) to our fixed tree (Part~II, Sec.~6.4), fix $L = R_j$, put $l_k = 2^k L$, $r = \varepsilon T$ for small fixed $\varepsilon > 0$, $\chi_r = p_{\mathrm{one}}^r$, $\eta_r = 1 - \chi_r$, and choose $K$ so that $l_K \ge C_4 r$ where $\varphi_{l_K}\chi_r$ vanishes. Form the telescope functional $A(v) = \sum_{0 \le k < K}[(\varphi_{l_k} - \varphi_{2l_k})\chi_r]_{l_k}(v)$, obeying $|A(v)| \le Cr$. Letting $\Delta_l$ denote the bounded unit forward velocity difference of $\varphi_l \chi_r$, summing by parts across the dyadic prefix comparisons gives
\begin{equation}
\begin{aligned}
& A(e^{-\ii H}v)-A(v)=[\Delta_L]_L(v)\\
&\quad+\sum_{1\le k<K}\!\big([\Delta_{l_k}]_{l_k}(v)-[\Delta_{l_k}]_{l_{k-1}}(v)\big)\\
&\quad+O(L^{-2})=[\Delta_L]_L(v)+O(L^{-1/2}).
\end{aligned}
\label{eq:virial-sum}
\end{equation}
The Hessian lower bound yields $\Delta_L \ge 2 q_L - C\eta_{c' r} - C/L$, where $q_L$ measures squared relative velocities at scale $L$. Integrating~\eqref{eq:virial-sum} over $0 \le t \le T$ and dividing by $T$, the boundary increments contribute $O(\varepsilon)$. To control the root tail $\eta_{c'r}$, omit $t < \epsilon' T$ at cost $C\epsilon'$ and evaluate $t \ge \epsilon' T$ using the slow-vector property at separation $\ge c''\varepsilon$.

We take limits in the strict order: first $T \to \infty$ and then approximant index $\nu \to \infty$ along a common iterated positive limit $\mathbb{M}$ shared across all levels, followed by $\epsilon' \downarrow 0$ and $\varepsilon \downarrow 0$. This yields (Part~II, Eq.~(6.6))
\begin{equation}
\mathbb{M}[q_{R_j}]_{R_j}(v(t)) \le C R_j^{-\gamma},
\label{eq:virial-bound}
\end{equation}
for a fixed exponent $\gamma > 0$ determined by the scale and symbol-derivative exponents. Applying the one-split insertion identity at $L = l = R_j$ (where distinct old parents are separated by $\gtrsim R_{j+1} \gg C R_j$, so classical partitions factor over parents) converts~\eqref{eq:virial-bound} into vanishing mean squared relative velocity for the actual output families $w_j(t) = V_j v(t)$ (Part~II, Sec.~6.5, Eq.~(6.7)), together with limiting stationarity and preservation of the invariant mass law.

\subsection{Late-step freezing and fixed-radius reconstruction}

Because the number of occupied rows is bounded above by $n_0$ and can only increase down the tree up to summable norm errors, histories cannot split indefinitely: for any late level $i$ and any $j > i$, the limiting weight of histories that undergo a further split between $R_j$ and $R_i$ is bounded by a sequence $\epsilon_i \to 0$ (Part~II, Secs.~7.1--7.2, Eq.~(7.3)).

At $a=R_i$ retain the no-split histories between $i$ and $j$. The adjoints $S_{R_s}^*$, $i\le s<j$, undo these steps in order of increasing radius. The errors in~\eqref{eq:left-inv} propagate with a norm cost bounded by $\prod_{s\ge i}(1+C R_s^{-1/2})$. Reverse the $a$ step separately at each terminal center tuple $\mathbf z\in(a\mathbb Z)^k$. With $R=C_9a$, the localized blocks have the form
\begin{equation*}
B_{\mathbf z}=\Phi(H_{\rm tot})\bigotimes_{d=1}^k[\phi_*(H_d)E_{z_d,R}],
\end{equation*}
where $\Phi$ and $\phi_*$ cut off total and individual energies below $4y$, with $\phi_*$ vanishing near zero (Part~II, Eq.~(7.5)). At each coarser step $D=R_s$, $i<s<j$, freeze the amplitude at these terminal centers, using the normalized translates $\beta_{z'}^D$ of the center window in Part~II, Eq.~(4.3):
\begin{equation}
b_{\mathbf{z}'}(\mathbf{z}) = \prod_{d=1}^k \beta^D_{z'_d}(z_d).
\label{eq:freeze-coeff}
\end{equation}
Set $\lambda = D^{2/p}$. Each local building block $B_{\mathbf{z}} g$ is prepared within radius $\lambda$ of the centers $\mathbf{z}$ up to $\Res_D \|g\|$. Avoiding all $k$ centers in one grid at scale $D$ leaves a single occupied tile per row where $j_{\mathrm{one}} = 1$ and the input/output slot transfers cancel. Comparing the exact symbol $\prod_d \beta^D_{z'_d}(z_d + D k_d / e_d)$ with~\eqref{eq:freeze-coeff} via Duhamel's formula and the centered boost bound (Part~I, Eq.~(6.2)) gives a per-tuple norm difference $\le C \lambda D^{-1} \|g\|$.

To sum over the polynomially many ($\le C(D^p/a)^k$) terminal tuples without losing a volume factor, partition the $\mathbf{z}$-lattice into at most $C(1 + \lambda/a)^k$ \emph{color classes} such that distinct tuples within any color class are separated by more than $4C\lambda$ in at least one coordinate. Distinct error vectors in the same color class are orthogonal up to $\Res_D$: in the separating coordinate, the interval transfer $T_X$ (Part~I, Eq.~(5.4)) fixes the interior preparation while its adjoint suppresses the exterior occupied preparation up to a rapid error. Summing over color classes and older indices yields (Part~II, Eq.~(7.7))
\begin{equation}
\begin{aligned}
C(1 + \lambda/a)^{k/2}\frac{\lambda}{D}\|g\|_{\ell^2} + \Res_D \|g\|_{\ell^2}
&\le C D^{-1 + (k+2)/p} \|g\|_{\ell^2} \\
&\le C D^{-1/2} \|g\|_{\ell^2},
\end{aligned}
\label{eq:color-err}
\end{equation}
since $k \le n_0$ and $p = 16(n_0+1)$ guarantee $(k+2)/p < 1/2$. Crucially, the frozen coefficient map acts \emph{before} summing over $\mathbf{z}$ and is contractive by the exact square partition. Stepping from $s=i+1$ through $j-1$ and applying the all-input adjoint norm~\eqref{eq:all-input} on the \emph{unfrozen} remaining adjoints accumulates a total freezing error $\le C \sum_{s > i} R_s^{-1/2}$, completely independent of $j$. Combining the non-splitting and freezing estimates constructs a uniform fixed-radius representation of the slow output family at radius $R = C_9 R_i$ for all $j > i$ (Part~II, Eq.~(7.8)):
\begin{equation}
\begin{gathered}
w_{j,h} = \sum_{\mathbf{z}} B_{\mathbf{z}} h_{h,\mathbf{z}} + r_{j,h}, \qquad
\sum_{h,\mathbf{z}} \|h_{h,\mathbf{z}}\|^2 \le C, \\
\mathbb{M} \sum_h \|r_{j,h}\|^2 \le C(\epsilon_i + a^{-1}).
\end{gathered}
\label{eq:reconst}
\end{equation}
In particular, $R=C_9R_i$ stays fixed as $j$ increases.

\subsection{Time-shift compactness and the mass law of slow vectors}

Let $\Xi(g) = \sum_{z \in a\mathbb{Z}} \phi_*(H) E_{z,R} g_z$ be the single-factor synthesis map; its operator norm is bounded independently of $a$ by Schur's test and Gevrey-2 distant Gram decay. Using the compact continuous-fiber operator $T_\rho$ of~\eqref{eq:Trho} at $\rho = 8R$, define the resolvent cutoff $Q = \tau(T_\rho + \tau)^{-1}$ on the occupied space. Inserting an averaged projection $E_{x,8R}$ ($|x-z|\le 1/2$) between $\phi_*(H)$ and $e^{\ii s H} E_{z,R}$ strengthens Part~I, Eq.~(6.4) to the time-shift bound (Part~II, Sec.~7.4, Eq.~(7.9))
\begin{equation}
\sup_{|s|\le R} \|Q e^{\ii s H} \Xi\| \le C\sqrt{\tau} + C e^{-c\sqrt{R}}.
\label{eq:time-shift-Q}
\end{equation}
Expanding the total energy cutoff inside $B_{\mathbf{z}}$ as a Fourier integral in $s$ and applying~\eqref{eq:time-shift-Q} to any selected factor $d$ (with $|s|>R$ decaying rapidly) avoids ever commuting $Q$ with the total energy cutoff. Applied to~\eqref{eq:reconst}, this yields the uniform tightness estimate (Part~II, Eq.~(7.10))
\begin{equation}
\limsup_{j \to \infty} \mathbb{M}\!\sum_{h:\#h=k}\!\|Q_d w_{j,h}\|^2
\le C(\epsilon_i + a^{-1} + \tau).
\label{eq:tightness}
\end{equation}

Passing to one further common positive limit $j \to \infty$, define for $1 \le k \le n_0$ positive functionals on bounded operators on $(\Ksp^\circ)^{\otimes k} \cong L^2(\mathbb{R}^k, \dd\mathbf{p}; \mathfrak{h}^{\otimes k})$ (Part~II, Sec.~8.1, Eq.~(8.1))
\begin{equation}
\begin{aligned}\omega_k(B)&=\lim_j\mathbb M\!\sum_{h:\#h=k}\!\langle w_{j,h},B w_{j,h}\rangle,\\
h_k(\mathbf p)&=\sum_{d=1}^k(M_d^2+p_d^2)^{1/2}.\end{aligned}
\label{eq:omegak}
\end{equation}
Here $\Ksp^\circ=\Ksp\ominus\mathbb C\Vac$ and $M_d$ acts on the $d$th internal factor. Writing $p_{\mathrm{tot}} = \sum_d p_d$ and $M^{(k)} = (h_k^2 - p_{\mathrm{tot}}^2)^{1/2}$, norm preservation, invariant-mass transport, and stationarity from Part~II, Secs.~6.2 and~6.5 give, for every bounded continuous function $g$ and real $s$ (Part~II, Eq.~(8.2)),
\begin{equation}
\begin{gathered}
\sum_{k=1}^{n_0} \omega_k(1) = 1, \qquad
\sum_{k=1}^{n_0} \omega_k\big(g(M^{(k)})\big) = \langle u, g(M) u \rangle, \\
\omega_k(e^{\ii s h_k} B e^{-\ii s h_k}) = \omega_k(B).
\end{gathered}
\label{eq:omegak-props}
\end{equation}

Restricting $\omega_k$ to the $C^*$-algebra $\Aalg_k = C_0(\mathbb{R}^k, \mathcal{K}_{\mathrm{comp}}(\mathfrak{h}^{\otimes k}))$ of continuous compact-operator fields gives, via Riesz representation on matrix units, a positive finite Borel measure $m_k$ and $m_k$-a.e.\ positive trace-one trace-class densities $\rho_k(\mathbf{p})$ such that (Part~II, Eq.~(8.3))
\begin{equation}
\omega_k(B) = \int_{\mathbb{R}^k} \Tr\!\big(\rho_k(\mathbf{p}) B(\mathbf{p})\big)\,\dd m_k(\mathbf{p}).
\label{eq:fiber-rep}
\end{equation}
The momentum measure can be singular. The factor $1-Q_d$ has compact continuous fibers with bounded momentum support, so $C_k=\prod_d(1-Q_d)\in\Aalg_k$. At any tolerance choose $i$ large, then $\tau$ small at that fixed radius, and use the $j$-limit of~\eqref{eq:tightness}. Since $\omega_k(1-C_k)\le\sum_d\omega_k(Q_d^2)^{1/2}$, this defect can be made arbitrarily small. Thus $m_k(\mathbb R^k)=\omega_k(1)$, and approximation by $C_k B C_k$ extends~\eqref{eq:fiber-rep} to bounded fields strongly continuous together with their adjoints.

We now execute the slow-space spectral argument of~\cite{G3} (Theorem~6.15) on~\eqref{eq:fiber-rep}. Testing stationarity on a countable dense family of compact fields at rational $s$ gives $[e^{\ii s h_k(\mathbf{p})}, \rho_k(\mathbf{p})] = 0$ for all $s \in \mathbb{R}$ at $m_k$-a.e.\ $\mathbf{p}$, while the output velocity estimate in Part~II, Eq.~(6.7), places the range of $\rho_k(\mathbf{p})$ inside the common-velocity subspace. Diagonalizing $h_k(\mathbf{p})$ on each finite-dimensional strictly positive eigenspace of $\rho_k(\mathbf{p})$ yields common-velocity eigenvectors with total energy $e$ and common velocity $v = p_{\mathrm{tot}}/e$:
\begin{itemize}
\item If $v \neq 0$, each factor energy is fixed to $p_d / v$ and its individual mass is fixed to $\sqrt{(p_d/v)^2 - p_d^2}$, so a nonzero joint spectral projection requires a point-mass atom in every factor $M_d$.
\item If $v = 0$, then $p_d = 0$ for all $d$ and the level set is $\sum_{d=1}^k M_d = e$. On any product vector, if any specified factor has nonatomic mass measure, integrating that factor last gives zero weight on the hyperplane $\sum_d M_d = e$; by density of finite sums of product vectors, only tuples of mass atoms contribute here as well.
\end{itemize}
In both cases, on these vectors $M^{(k)}$ reduces to a finite sum $\sum_{d=1}^k m_d$ of individual mass eigenvalues of $M$. By separability of $\Ksp$, the collection of all such finite sums over $1 \le k \le n_0$ is countable. Since~\eqref{eq:omegak-props}--\eqref{eq:fiber-rep} identify finite Borel measures by their continuous tests, the spectral measure of $M$ on $u$ is concentrated on that countable set itself (not merely its closure). Consequently $u$ lies in the closed span of the positive point-mass eigenspaces $\mathfrak{p} \subset \Ran\,\Omega_+ = \mathcal{R}$ (whether or not a particular sum is itself an eigenvalue, its spectral projection vanishes if not). The wave isometry acts by inclusion on the one-body space. Because $u \perp \mathcal{R}$, this forces $u = 0$, closing the energy induction.

\section{Time Reversal, Ordered Physical Channels, and Discussion}
\label{sec:channels}

\subsection{Exhaustion and negative-time wave operators}

By Sec.~\ref{sec:exhaustion}, $\Ran\,\Omega_+ \supset 1_{[0,nb)}(H)\Ksp$ for every $n \ge 1$. Taking the increasing union of these energy subspaces \emph{last} (after all finite-energy estimates, whose constants may depend on $\lambda, \mu$, and $y$) proves surjectivity on the extended space (Part~II, Sec.~8.2):
\begin{equation}
\Ran\,\Omega_+ = \Ksp.
\label{eq:exhaust-K}
\end{equation}

To construct the incoming ($t \to -\infty$) wave operator, transport the entire construction to the conjugate Hilbert space via the canonical antiunitary $C$, setting $H' = C H C^{-1}$, $P' = -C P C^{-1}$, and $K' = C K C^{-1}$ with the conjugate time-zero algebras. This reflects physical time while preserving spatial positions:
\begin{equation}
e^{-\ii t H'} C = C e^{\ii t H}, \qquad e^{-\ii x P'} C = C e^{-\ii x P},
\label{eq:time-refl}
\end{equation}
preserving $\ii[H', K'] = P'$, the gap $b = m/2$, causal localization, and both signs of the modular boost bound. Applying the positive-time exhaustion theorem in this conjugate theory and conjugating back on both domain and range yields a linear unitary wave operator $\Omega_- : \Gamma_s(\mathfrak{p}) \to \Ksp$ implementing the $t \to -\infty$ product limit, with incoming spatial positions ordered oppositely to original velocities.

\subsection{Even projection after Fock space and intervening vacua}

Decompose $\mathfrak{p} = \mathfrak{p}_0 \oplus \mathfrak{p}_1$ into its even ($Z=+1$) and odd ($Z=-1$) subspaces, carrying the neutral $(+,+)$ translations and the right-soliton translations of~\eqref{eq:ext-net}, respectively; composing with $\theta$ yields the $(-,-)$ and $(-,+)$ sectors with identical translations. Because the grading $Z$ commutes with translations, auxiliary energy cutoffs, and simultaneous copy exchanges, the localized packet representatives of Sec.~\ref{sec:wave} can be chosen $Z$-homogeneous by two-term averaging, yielding (Part~II, Sec.~8.3, Eq.~(8.4))
\begin{equation}
Z \Omega_\pm = \Omega_\pm \Gamma_s(1 \oplus (-1)).
\label{eq:grading-omega}
\end{equation}
Thus the even Fock space $\Gamma_s(\mathfrak{p})_{\mathrm{even}}$ (zero-particle vacuum plus states with an even number of odd kink/antikink packets and any number of even neutral packets) maps unitarily onto the physical $+$ block $\Hil_+ = \{Z = +1\} \subset \Ksp$ via the restrictions $U_\pm = \Omega_\pm|_{\Gamma_s(\mathfrak{p})_{\mathrm{even}}}$.

To verify that $U_\pm$ implements the exact asymptotic vacuum topology of Sec.~\ref{sec:model}, take a normalized separated product $B_t$ of $Z$-homogeneous localized creators of even total degree ordered from left to right in spatial position. On the first block $\Hil_+$, $B_t$ consists of even local operators and paired sign transporters. Any local observable $O_t \in F$ inserted a growing distance inside the spatial gap to the right of $r$ packets of degrees $e_1, \dots, e_r \in \{0,1\}$ obeys the exact right-half-line commutation law from~\eqref{eq:ext-net} (Part~II, Eq.~(8.5)):
\begin{equation}
O_t B_t = B_t\,\theta^{e_1 + \cdots + e_r}(O_t).
\label{eq:probe-flip}
\end{equation}
Since $B_t^* B_t$ reduces to the product of the even local squares of the creators on $\Hil_+$ with bounded creator costs, separating $O_t$ from both flanking groups and applying pure-phase norm clustering~\eqref{eq:norm-cluster} gives
\begin{equation}
\lim_{t \to \pm\infty} \frac{\langle B_t \Vac_{\mathrm{vac},+}, O_t B_t \Vac_{\mathrm{vac},+} \rangle}{\|B_t \Vac_{\mathrm{vac},+}\|^2}
= \omega_+\big(\theta^{e_1 + \cdots + e_r}(O)\big).
\label{eq:vac-test}
\end{equation}
Consequently, every odd packet switches the intervening vacuum between $+$ and $-$, every even packet preserves it (identifying $\theta$-reflected neutral packets inside $-$ intervals), and total even parity guarantees that both outer asymptotic vacua are $+$.

On each finite list of positive mass shells of even total degree, velocity diagonals have measure zero; ordered simple tensors away from diagonals are dense, and standard $\sqrt{n!}$ symmetrization maps one ordered velocity chamber isometrically into $\Gamma_s(\mathfrak{p})_{\mathrm{even}}$ (with spatial order aligned with velocity for $t\to+\infty$ and reversed for $t\to-\infty$). The ranges $\Ran\,U_+$ and $\Ran\,U_-$ therefore coincide precisely with $\Hil_+^{\mathrm{out}}$ and $\Hil_+^{\mathrm{in}}$. For any joint spectral Borel set $\Delta \subset \mathbb{R}^2$, Pythagoras' identity for the reducing projection $Q_\pm = U_\pm U_\pm^*$ gives~\eqref{eq:spectral-id} prior to exhaustion; inserting~\eqref{eq:exhaust-K} and~\eqref{eq:grading-omega} forces $Q_\pm = 1_{\Hil_+}$, eliminating the residual term and proving $\Hil_+^{\mathrm{in}} = \Hil_+^{\mathrm{out}} = \Hil_+$ (Part~II, Eqs.~(8.6)--(8.7)). Simultaneously, since the odd block $\{Z=-1\} \cong \Hil_+$ is nonzero, surjectivity~\eqref{eq:exhaust-K} and~\eqref{eq:grading-omega} force $\mathfrak{p}_1 \neq \{0\}$: the kink sector must possess at least one positive mass eigenvalue of at least $m/2$.

\subsection{Physical outlook}

The unitary scattering matrix $U_+^*U_-$ acts on matched lists. Its definition permits changes of particle number and conversion between neutral particles and kink--antikink pairs. The mass eigenvalues and the transition amplitudes as functions of the couplings are separate spectral and dynamical questions.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820326/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820326}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}